\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\leansource}[3]{%
  T.-A. Vu-Le, \emph{#1}, Lean~4 formalization of #2 (2026).
  \newline\url{#3}.}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\ee}{\mathrm e}

\newcommand{\Rn}{\mathcal R_n}
\newcommand{\D}{\mathcal D_n}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\fall}[2]{(#1)_{#2}}

\hypersetup{
  pdftitle={Disconnection in the random d-process and Wormald's cubic conjecture},
  pdfauthor={Formal Network Science},
  pdfsubject={Wormald's Conjecture~6.1 on disconnection given a cubic finish},
  pdfkeywords={Random graph process, degree restriction, connectivity, conditional edge order, small components}
}

\title[Disconnection in the random $d$-process]{Disconnection in the random $d$-process\\and Wormald's cubic conjecture}
\author{Formal Network Science}
\date{}

\begin{document}

\begin{abstract}
Start with $n$ isolated vertices and repeatedly add a uniform
missing edge whose endpoints have degree below three.
Ruci\'nski and Wormald predicted that, given a cubic finish,
the chance of disconnection decays as $cn^{-2}$. Zixuan He
obtained the law $C_3/(\log n)^8$ for even $n$. We give
a short proof that rules out every inverse-square law.

Four vertices can remain untouched until all others reach
degree three. They must then form an isolated clique. A
recurrence that allows the clique edges to arrive earlier
gives the full asymptotic.

For every fixed degree limit $d\ge3$ and even $dn$ we obtain
disconnection probability asymptotic to $C_d/(\log n)^{d^2-1}$
given a regular finish. Conditional on disconnection and
regularity, inserting the edges of a clique on $d+1$ vertices
into an independent run on the remaining vertices reproduces
the full edge order up to vanishing total variation error.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}

Imagine arranging introductions at a meeting. Everyone can meet
up to three people. At each step choose uniformly among pairs who
have not met and who both have room for another meeting. Stop
when no such pair remains.

Even if everyone meets three people, the group can split into
separate circles. Four people might each meet the other three
and nobody else. How often does the group split so that some
people cannot reach one another by any chain of introductions?

Represent the $n$ people by labeled vertices and each meeting by
an edge. A graph in which every vertex has three neighbors is
\emph{cubic}. For even $n$ let $p_n$ be the chance of disconnection
given a cubic finish. Wormald's 1999 survey~\cite[Conjecture~6.1,
p.~48 of the author's version]{survey} records the prediction
of Ruci\'nski and Wormald~\cite{connected} that $p_n\sim c n^{-2}$
with $c\approx0.25$.

Thus doubling the group size should eventually cut the probability
by a factor close to four. This is the right power of $n$ for a
uniformly sampled cubic graph. Simulations of the sequential rule
for $20$ to $80$ people supported it~\cite[pp.~68--69]{connected}.

\subsection{The answer}

The prediction fails. Zixuan He~\cite[Theorem~3]{he} gives
the cubic asymptotic $p_n\sim C_3/(\log n)^8$. There is a
short proof that rules out the inverse-square law without
computing the constant. Four vertices can stay untouched
until every other vertex has degree three. They must then
form a separate clique. Even this particular way to split
the graph occurs too often.

\begin{mainanswer}
For some constant $b>0$ and all sufficiently large even $n$, the
probability of a cubic finish is positive and
\[
 p_n\ge\frac{b}{(\log n)^8}.
 \qquad\text{In particular,}\qquad n^2p_n\longrightarrow\infty .
\]
\end{mainanswer}

The conjecture would make $n^2p_n$ approach a number near $0.25$.
But $n^2$ grows faster than $(\log n)^8$, so the lower bound
forces $n^2p_n$ to grow without limit. This rules out every
constant in the proposed inverse-square law. Theorem~\ref{ext:law}
gives the actual rate of decay.

\subsection{Extensions}

How often does a given group separate, and which groups
account for most disconnections? Allow a fixed degree limit $d\ge3$ and call
a finish \emph{regular} when every vertex has degree $d$.
When conditioning on regularity we take $n$ with $dn$ even.
Write $K_s$ for the complete graph on $s$ vertices, in which
every pair is joined. Logarithms are natural.

\begin{extension}[A prescribed group, Section~\ref{sec:prescribed}]\label{ext:shape}
Fix a $d$-regular graph $F$ on $k$ specified vertices. The
probability of a regular finish in which these vertices induce
exactly $F$ and have no links to the rest is asymptotic to
\[
 b_F\big[n(\log n)^{d-1}\big]^{-k}
\]
for a computable constant $b_F>0$.
\end{extension}

This lets us compare the shapes of rare isolated groups. For
example, given a cubic finish with a component of size six, the
probability of a triangular prism component tends to about
$0.8703$. The only other possible shape on six vertices has
two groups of three with all nine links between them.

The smallest isolated regular group has $d+1$ people, all of
whom must meet one another. Can the many possible larger
groups outweigh these smallest cliques? Summing over cuts
shows that the cliques dominate for every fixed $d\ge3$.

\begin{extension}[Disconnection and the typical split, Section~\ref{sec:law}]\label{ext:law}
For each fixed $d\ge3$, with $C_d=b_{K_{d+1}}/(d+1)!$,
\[
 \PP(\text{disconnected}\mid\text{regular})
       \sim\frac{C_d}{(\log n)^{d^2-1}} .
\]
Given disconnection and regularity, the graph consists of a
$K_{d+1}$ and a connected remainder with probability tending to one.
Without conditioning on regularity, the probability of disconnection
for $d=3$ and even $n$ is asymptotic to $6/(\log n)^4$.
\end{extension}

In the cubic case $p_{2n}/p_n$ tends to one, far from the
predicted $1/4$. Almost every disconnected cubic finish has a
group of four as in the meeting example. Without the regularity
condition, the small group usually has just two people for even
$n$. Theorem~\ref{main:disconnection} gives the law for every
fixed $d\ge3$ and both parities.

Knowing the final graph leaves a question about time. Do
edges in the isolated group distort the order of meetings
elsewhere? We can test this even if we record every accepted
edge.

\begin{extension}[Reconstructing the edge order, Section~\ref{sec:order}]\label{ext:order}
Given disconnection and regularity, the law of the entire ordered
edge list is within $o(1)$ in total variation of the following
experiment. Choose $d+1$ vertices uniformly, run the ordinary
process on the remaining vertices and insert the clique edges
according to an independent schedule with law $\mu_{K_{d+1}}$
defined in Section~\ref{sec:schedules}.
\end{extension}

No test of the recorded order can distinguish the two experiments
with a probability difference bounded away from zero. In particular,
the run on the remaining vertices needs no conditioning.

How far back from the last edge must we look to see the
whole clique? A typical run and the average over runs give
different answers.

\begin{extension}[The cubic constant and the last edges, Section~\ref{sec:cubic}]\label{ext:median}
The constant in Theorem~\ref{ext:law} satisfies
$74.310320052973<C_3<74.310320052978$.
Given a disconnected cubic finish, count backwards from the end
until all six edges of some $K_4$ component have appeared. Assign
zero if there is no such component. For all sufficiently large even
$n$ the unique median of this count is nine, while its mean tends
to infinity.
\end{extension}

In more than half of these runs, the last nine edges contain the
whole clique. Looking only at the last eight misses it more than
half the time. A small probability that its first edge came much
earlier makes the average grow.

\subsection{Prior work}

Ruci\'nski and Wormald~\cite{orig,connected} proved that for
fixed $d\ge3$ the terminal graph is connected with high
probability and that regularity has probability tending to
one along even $dn$. Their analysis of a prescribed $K_4$
in~\cite[Section~2]{connected} sums over possible orders and
times of insertion. The resulting upper bound suffices for
asymptotic connectedness.

Hofstad~\cite{hof} determined the limiting times at which
the minimum degree increases. Ruci\'nski and
Wormald~\cite{sharp} obtained sharp degree counts and
saturation probabilities. For even $dn$ the probability of a
nonregular finish is asymptotic to $(d-1)/\log n$. For odd
$dn$ their proof identifies a vertex of degree $d-3$ as the
leading cause of failure to saturate. Their factorial moment
estimate~\cite[Theorem~1.5]{sharp} supplies another route to
the lower bound, by passing to a fixed number of remaining
steps as in Section~\ref{sec:counts}.

Zixuan He~\cite[Theorem~3, (10), pp.~6--7]{he} identifies the
isolated $K_4$ as the leading cubic obstruction and expresses
$C_3$ using exponential edge times and a common exterior
process. His Theorem~1 with all cross counts zero gives
the small deficient clique probabilities in
Proposition~\ref{prop:tiny}. His Theorem~2 treats vertex
connectivity. For that stronger property,
Wang~\cite[Theorem~1.1]{wang} gives failure probability
of order $(\log n)^{-3(d-1)}$ conditional on regularity. Here a discrete recurrence gives the
disconnection law for all fixed $d\ge3$ and the conditional
edge order for arbitrary prescribed regular groups.

The local limit of R\'ath, Sz\H oke and Warnke~\cite{local}
describes typical neighborhoods. Molloy, Surya and
Warnke~\cite{msw} distinguish the process from uniform
sampling for bounded degree sequences far from regularity.
For fixed regular degree $d\ge31$, Harangi and
M\'arton~\cite{hm} distinguish the laws by cycle counts.
Disconnection has probability tending to zero in both
models, so its different rates alone cannot decide
contiguity.

\subsection{Proof strategy}

The main proof reserves a specified set of vertices by requiring
each new edge to avoid it. We bound the probability of finishing
the rest of the graph under this restriction. When four vertices
are left untouched in the cubic case, the remaining edges must
join them into a clique. At the moment when the rest is full,
the untouched vertices identify the reserved set, so we can add
the probabilities over all its possible locations.

To get the leading constant, we must allow edges inside the group
before the rest of the graph fills up. Section~\ref{sec:prescribed}
proves Theorem~\ref{ext:shape} by tracking the opportunities for
an edge to leave the group and solving a recurrence for the last
steps. Section~\ref{sec:law} bounds the probability of larger
splits and derives the asymptotic in Theorem~\ref{ext:law}.
Keeping the edge labels and times in the recurrence gives
Theorem~\ref{ext:order} in Section~\ref{sec:order}. A backward
calculation in Section~\ref{sec:cubic} bounds $C_3$ and determines
the median in Theorem~\ref{ext:median}.

\section{Proof of the main theorem}\label{sec:proof}

We use the same rule for every integer degree limit $d\ge1$.
Start with a simple graph on $n$ labeled vertices and no edges.
At each step choose uniformly among missing edges with both
endpoints of degree less than $d$. Such vertices are called
\emph{active}. Write $G_n$ for the graph when no eligible edge
remains, $\Rn$ for a $d$-regular finish and $\D$ for disconnection.
Thus $p_n=\PP(\D\mid\Rn)$ when $d=3$. Put
\[
 D=d-1,\qquad Z_n=n(\log n)^D .
\]
For a specified set of $k$ vertices we seek a probability at
least a constant times $Z_n^{-k}$ of keeping them untouched
until all other vertices have degree $d$.

\subsection{Completing a partial graph}
Here $d\ge1$ suffices. Write $r_v=d-\deg(v)$ for the residual
degree. The \emph{deficit} on a vertex set is the sum of its residual
degrees. We count ordered pairs in this section. Each eligible edge
appears in both orientations and either gives the same next graph.

\begin{lemma}\label{lem:terminal}
If the process is held fixed after stopping, its law after
$\lfloor dn/2\rfloor$ steps is unchanged by any further number of
steps.
\end{lemma}
\begin{proof}
Every accepted edge decreases total deficit by two. Either the
process has already stopped or the remaining deficit is at most one.
\end{proof}

\begin{lemma}\label{lem:completion}
A simple graph on $U$ of maximum degree at most $d$ with even
deficit at least $4(d+1)^3$ extends on $U$ to a simple $d$-regular graph.
\end{lemma}
\begin{proof}
Choose an extension maximizing the number of added edges subject to
the degree bound. If some deficit remains, the active vertices form a
clique of order at most $d$. Choose two units of remaining deficit,
at $x,y$ say, allowing $x=y$. The initial active population was at
least $4(d+1)^3/d>d+2(d+1)^2$. Every initially active vertex except
possibly the final active ones meets an added edge. The union of
the closed neighborhoods of $x,y$ has size at most $2(d+1)$, so
at most $2(d+1)^2$ vertices are in this union or adjacent to it.
Some added edge $uv$ therefore avoids both closed neighborhoods.
Replace $uv$ by $xu,yv$. This preserves simplicity and the degree
bound and increases the number of added edges.
\end{proof}

\subsection{Reserving a set of vertices}
Fix a set $S$ of size $k$, put $U=S^c$, and let $B_U$ be the
event that at step $d|U|/2$ the vertices of $U$ are all saturated
and those of $S$ are untouched. We use this event only for even
$d|U|$.

\begin{lemma}\label{lem:reservation}
For fixed $d\ge1$ and $k\ge0$ there are $c>0,n_0$ such that for
$n\ge n_0$ and every $U$ as above,
\[
 \PP(B_U)\ge c Z_n^{-k}.
\]
\end{lemma}
\begin{proof}
Consider a partial graph confined to $U$, with deficit $2i$
there. Write $a$ for its active population in $U$, $F$ for the
number of eligible ordered pairs there, and $T$ for the total
number of eligible ordered pairs. Then
\begin{equation}\label{eq:basic}
 2i/d\le a\le 2i,\qquad F\ge a(a-d),\qquad T\le F+2ka+k^2 .
\end{equation}
Indeed each active vertex excludes itself and at most $d-1$
neighbors. Put $t=2(d+1)^3$. For $i\ge t$, we have $a\ge2d$
and $F\ge i^2/d^2$.

Choose $B\ge1$ and assign an active vertex of $U$ weight
$w_v=B^{r_v-1}$, giving weight zero to saturated vertices. Let
$L=\sum_{v\in U}w_v$. After an eligible pair $xy$ within $U$
the new weight sum $L_{xy}$ satisfies
\[
 L-L_{xy}\ge (1-1/B)(w_x+w_y).
\]
For $i>t$ each $L_{xy}$ is positive. The tangent inequality
$(1-u)^{-k}\ge1+ku$ and the partner count give
\[
 \sum_{xy}\left(\frac L{L_{xy}}\right)^k
   \ge F+2k(1-1/B)(a-d).
\]
The sum ranges over the $F$ ordered pairs. Its shortfall from $T$
is at most $k^2+2kd+4ki/B$. For
\[
 H=d^2(k^2+2kd+4k),\quad
 M_i=\exp[-H(1-1/i+\log(i)/B)]
\]
we have
\[
 \frac{M_{i-1}}{M_i}\ge
 1+H\left(\frac1{i^2}+\frac1{iB}\right).
\]
This follows by subtracting exponents, using
$\log(i/(i-1))\ge1/i$. Multiplying the lower bound on the sum
by $M_{i-1}/M_i$ covers the shortfall by \eqref{eq:basic}.

It follows by induction that the chance of saturating $U$ in the next
$i$ steps without touching $S$ is at least
\[
 (2t+k)^{-2t} M_i L^{-k}.
\]
For $i=t$, follow a fixed completion supplied by
Lemma~\ref{lem:completion}. At most $2t+k$ vertices are active,
so this path alone has probability at least $(2t+k)^{-2t}$.
Also $M_t\le1$ and $L\ge1$. For the induction step sum the
bounds at the $F$ children and divide by $T$.

Initially $i=d|U|/2$. Take $B=1+\log i$. Then $M_i\ge\ee^{-2H}$
and $L=|U|B^{d-1}\le 3^{d-1}Z_n$ for all large $n$.
\end{proof}

\subsection{From one reserved set to disconnection}

\begin{corollary}\label{cor:fixed}
For $dn$ even and any prescribed $d$-regular $F$ of fixed order $k$,
the probability of finishing regular with all edges of $F$ present
is at least $c_{d,k}Z_n^{-k}$ for all large $n$, with $c_{d,k}>0$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:reservation} with $S=V(F)$. The only
remaining active vertices are in $S$. Following any fixed ordering
of the $dk/2$ target edges has probability at least
$(k+1)^{-dk}$. Each is eligible when its turn comes.
\end{proof}

\begin{proposition}\label{prop:clique}
For fixed $d\ge1$, all sufficiently large $n$ with $dn$ even satisfy
\[
 \PP(\Rn\cap\D\cap\{G_n\text{ has a }K_{d+1}\text{ component}\})
   \ge c_d(\log n)^{-(d^2-1)}
\]
for some $c_d>0$.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:reservation} with $k=d+1$. The events $B_U$
for different choices of the $k$-set are disjoint, since the active
set at the common step identifies $S$. The remaining graph on
$S$ necessarily fills to a clique. Sum over locations, using
$\binom nk\ge(n/2)^k/k!$ for $n\ge2k$.
\end{proof}

\begin{proposition}\label{thm:lower}
For fixed $d\ge1$, both $\PP(\Rn\cap\D)$ and $\PP(\D\mid\Rn)$
are at least $c_d(\log n)^{-(d^2-1)}$ for all sufficiently large
$n$ with $dn$ even. In particular $\PP(\Rn)>0$ there.
\end{proposition}
\begin{proof}
Apply Proposition~\ref{prop:clique} and $\PP(\Rn)\le1$.
\end{proof}

\begin{corollary}\label{cor:wormald}
For $d=3$, along even orders, $n^2\PP(\D\mid\Rn)\to\infty$.
\end{corollary}
\begin{proof}
Use Proposition~\ref{thm:lower} and $(\log n)^8\le8!\,n$ from the
exponential series.
\end{proof}

For $d=3$, Proposition~\ref{thm:lower} and
Corollary~\ref{cor:wormald} prove the main theorem.

\subsection{A lower bound from degree counts}\label{sec:counts}

The degree counts of Ruci\'nski and Wormald give a second proof
of the lower bound for $d\ge3$. Put $k=d+1$, $dn$ even and
$N=dn/2$. By \cite[Theorem~1.5]{sharp}, the probability
that a specified $k$-set is untouched after $N-t$ steps is
asymptotic to $(2D!\,t/Z_n)^k$ whenever $t\to\infty$ and
$t<\log n$. Indeed, divide the $k$th falling factorial moment of
the isolated-vertex count by $n(n-1)\cdots(n-k+1)$. The process
reaches $N-t$ for $2t>d^2$, since at termination the active
vertices form a clique of order at most $d$ and the total deficit
is at most $d^2$. For every sufficiently large \emph{fixed} $t$,
the probability is at least $\tfrac12(2D!\,t/Z_n)^k$ for all
sufficiently large $n$ depending on $t$.
Otherwise one could take successive counterexamples with
$t\to\infty$, choosing $n$ large enough that $t<\log n$ and filling
the gaps with $t=\lfloor\sqrt{\log n}\rfloor$.

Fix such a $t=M+dk/2$ with $2M\ge4(d+1)^3$. If the set is untouched,
the exterior has deficit $2M$, the sum of its remaining degrees.
By Lemma~\ref{lem:completion} it can be filled in $M$ further steps
with probability at least $(2M+k)^{-2M}$, since at most $2M+k$
vertices are active. At step $N-dk/2$ the untouched set is then
identified by the active vertices and must fill to a clique. Summing these
disjoint events gives a lower bound of order $(\log n)^{-kD}$.
A related
completion switching occurs in \cite[Appendix~A.3, proof of
Lemma~22]{msw}.

\section{The probability of a prescribed group}\label{sec:prescribed}
From here on $d\ge3$ is fixed unless stated otherwise. To prove
Theorem~\ref{ext:shape}, we first estimate the chance of avoiding
the group. We then account for all the orders in which a prescribed
internal graph can form.

\subsection{Components of prescribed shape}\label{sec:shapes}
For a fixed labeled graph $F$ on a prescribed $k$-set, let $[F]$
mean that the induced graph is $F$ and there are no edges from the
set to its complement. For a nonnegative
integer $r$ write $\fall xr=x(x-1)\cdots(x-r+1)$, with $\fall x0=1$.

\begin{theorem}\label{main:components}
Let $d\ge3$. For every fixed $d$-regular graph $F$ of order $k\ge1$,
possibly disconnected, there is a finite $L_F>0$ such that for $dn$ even
\begin{equation}\label{eq:prescribed}
 \PP([F]\cap\Rn)\sim [2D!]^k L_F Z_n^{-k}.
\end{equation}
Here $L_F$ is the limit of $j^kP_{E(F)}(j)$ for the terminal
recurrence \eqref{eq:rec}.
\end{theorem}

Section~\ref{sec:terminal} gives shrinking rational intervals for
$L_F$. Take a fixed finite list of pairwise nonisomorphic
connected $d$-regular graphs $F_i$. Let $X_i$ count the components
of $G_n$ isomorphic to $F_i$.

\begin{corollary}\label{cor:mixed}
For $d\ge3$ and fixed nonnegative integer multiplicities $r_i$, let
$F$ be the disjoint union of $r_i$ copies of each $F_i$, of total
order $k>0$. Then, along $dn$ even,
\begin{equation}\label{eq:mixed}
 \E\left[\prod_i \fall{X_i}{r_i}\,\middle|\,\Rn\right]
 \sim \frac{[2D!]^k L_F}{\prod_i |\Aut F_i|^{r_i}}(\log n)^{-kD}.
\end{equation}
\end{corollary}

When every $r_i=0$ the product in \eqref{eq:mixed} is identically
one, so its conditional mean is one whenever $\PP(\Rn)>0$.

Small nonregular components have a different parity constraint.
Every terminal component of order $k\le d$ must be complete with
a regular exterior, since all vertices of that component are
active and every pair of active vertices is adjacent. In particular
$d(n-k)$ must be even.

The next estimate is the zero cross-count case of
\cite[Theorem~1, (6)]{he}, divided by $\binom nk$ to prescribe
the locations. It follows here from the same exposure estimates as
the regular case.

\begin{proposition}\label{prop:tiny}
For $d\ge3$, $1\le k\le d$ and $d(n-k)$ even, a prescribed
$k$-set satisfies
\begin{equation}\label{eq:tiny}
 \PP([K_k])\sim (2k-1)!!\,(D!)^k Z_n^{-k}.
\end{equation}
\end{proposition}

\subsection{How long the prescribed group waits}

A specified set of $k$ untouched vertices competes for partners
with the active vertices of its exterior. If $A$ exterior vertices
are active and $F$ unordered exterior pairs are eligible, the probability
of another exterior edge is $F/(F+kA+\binom k2)$. The sum of the
ratios $A/F$, with a small quadratic correction, measures how
much opportunity the set has had to receive an edge.

Suppose $d(n-k)$ is even and $k$ is fixed. When the exterior
is $M=\lfloor\log\log(n-k)\rfloor$ edges short of regularity,
typically its remaining work is to match $2M$ vertices. The
chance of leaving the prescribed set untouched
until then is about $(2D!\,M/Z_n)^k$ along a typical exterior
history. A finite recurrence gives a further factor of order
$M^{-k}$ for success from that point. The powers of $M$ cancel.

The difficulty is that conditioning on an empty cut favors exterior
histories with unusually little exposure. An exceptional probability
of $o(1)$ can swamp the desired probability of order $Z_n^{-k}$.
Section~\ref{sec:exposure} bounds the lower tail of exposure by a
product supermartingale. Section~\ref{sec:small} combines this
bound with the cost of avoiding crossings, including histories with
early internal edges.

The recurrence in Section~\ref{sec:terminal} then gives the
constant for each shape.

\subsection{A discrete exposure variable}\label{sec:exposure}

Consider the process on $m$ vertices. In this and the following
sections $F_i$ counts eligible \emph{unordered} pairs at index $i$,
where the total deficit is $2i+\varepsilon$ and
$\varepsilon\in\{0,1\}$ is the parity of $dm$. Thus the index
decreases by one per accepted edge. With $A_i$ active vertices,
\begin{equation}\label{eq:counts}
 2i/d\le A_i\le2i+1,\qquad
 A_i(A_i-d)/2\le F_i\le\binom{A_i}{2}.
\end{equation}
In particular all indices down to $M\ge100d^2$ are reached for
$m$ large enough. Write
\[
 \delta_i=A_i/F_i,\qquad h_i=\delta_i+4\delta_i^2,\qquad
 H_i=\sum_{j>i}h_j ,
\]
where all indices start at or below $\lfloor dm/2\rfloor$.
The value $H_i$ is the accumulated \emph{exposure} upon reaching
$i$. The interval of the next step has known length $h_i$ before
the pair is chosen. The linear term approximates the probability
that a given active vertex participates. The quadratic term makes
a product inequality hold in the desired direction at every step.

For an integer $r$ define
\[
 f_r(x)=\PP\{\Pois(x)<r\}
       =\ee^{-x}\sum_{0\le i<r}\frac{x^i}{i!},\qquad f=f_d .
\]
An empty sum is zero.
Fix a budget $T\ge0$. Starting from the empty graph, stop at index
$M$ or just before the first step with $H_i+h_i>T$, whichever
comes first. For $b\ge0$ an integer, use the random variable
\[
 Y_b=\sum_v f_{r_v-b}(T-H_i)
\]
at the stopping state, with residual degrees measured there. The
following estimates hold for every $d\ge1$ and
$100d^2\le M\le\lfloor dm/2\rfloor$.

\begin{lemma}\label{lem:mean}
The stopped mass has expectation
\[
 \E Y_b\le\exp(600d^4/M)\,m f_{d-b}(T).
\]
\end{lemma}
\begin{proof}
Suppress the index $i$ at a step taken before stopping, and put
$x=T-H_i-h\ge0$. By \eqref{eq:counts},
$2F\ge i^2/d^2$, $\delta\le6d^2/i\le1/10$,
$h\le2\delta\le1/2$. Each active vertex is chosen with probability
$q\in[\delta-d/F,\delta]$. For $r=r_v-b>0$ the conditional
expectation of its next summand is
\[
 f_r(x)-q(f_r(x)-f_{r-1}(x)).
\]
For the present summand, allow zero or one arrival in a Poisson
increment of mean $h$ to obtain
\[
 f_r(x+h)\ge (1-h)(f_r(x)+h f_{r-1}(x)).
\]
Subtracting, the possible increase is at most
$(d/F+8\delta^2)f_r(x)$ since $h-q\le d/F+4\delta^2$
and $h^2\le4\delta^2$. The present summand is at least $f_r(x)/2$.
This bounds the expected multiplier by
$1+2(d/F+8\delta^2)\le1+600d^4/i^2$. Terms with $r\le0$ remain
zero. Sum over vertices, hold the mass fixed upon stopping, and
iterate using $\sum_{i>M}i^{-2}\le1/M$.
\end{proof}

\begin{lemma}\label{lem:tailtest}
For $0<c\le1/2$ and $z\in\mathbb R$,
\begin{equation}\label{eq:exposuretail}
 \PP(Y_0\le z)\le
  \exp\left(\frac{cz}{2(1-c)}-\frac c2\,m f(T)\right).
\end{equation}
\end{lemma}
\begin{proof}
Let $u_r(x)=1-c f_r(x)$. At remaining budget $x+h$, use the product
$\prod_v \sqrt{u_{r_v}(x+h)}$. At the smaller budget $x$ write
\[
 s_v=u_{r_v-1}(x)/u_{r_v}(x)-1\in[0,1].
\]
At fixed $x$, adding $vw$ multiplies the product by
$\sqrt{(1+s_v)(1+s_w)}\le1+(s_v+s_w)/2$. Its conditional mean
multiplier is therefore at most $1+\frac\delta2\sum_v s_v$.

On the other hand an initial Poisson count $r-1$ followed by a
positive increment gives
\[
 u_r(x+h)\ge u_r(x)\left(1+(1-\ee^{-h})
                 \left(\frac{u_{r-1}(x)}{u_r(x)}-1\right)\right).
\]
The same inequality holds trivially for $r=0$. Since
$1-\ee^{-h}\ge h/(1+h)\ge\delta+\delta^2/4$, taking square
roots gives a factor at least $1+\delta s_v/2$ at every vertex.
Their product is at least $1+\frac\delta2\sum_v s_v$. Thus the
stopped product is a supermartingale. Initially it is at most
$\exp(-cm f(T)/2)$. At stopping it is at least
$\exp(-cY_0/[2(1-c)])$ by $\log(1-u)\ge-u/(1-u)$ for $0\le u<1$.
Markov's inequality proves the claim.
\end{proof}

\begin{corollary}\label{cor:fast}
For $100d^2\le i\le\lfloor dm/2\rfloor$, $T\ge0$ and $0<c\le1/2$,
\begin{equation}\label{eq:fast}
 \PP(H_i\le T)\le
 \exp\left(\frac{c(2i+1)}{2(1-c)}-\frac c2\,m f(T)\right).
\end{equation}
\end{corollary}
\begin{proof}
Use $M=i$ in Lemma~\ref{lem:tailtest}. On the indicated event the
index is reached and $Y_0\le A_i\le2i+1$.
\end{proof}

\subsubsection{The population near saturation}
Let $D=d-1$, $d\ge2$, and
\[
 \beta_r=\log m+D\log\log m-\log(2D!\,r).
\]

\begin{proposition}\label{prop:population}
Let $M=M(m)\to\infty$ with $M^3=o(\log m)$. Then
\begin{equation}\label{eq:clock}
 H_M=\beta_M+o_{\PP}(1).
\end{equation}
Moreover, with probability tending to one, at index $M$ the
$2M+\varepsilon$ active vertices all have residual degree one
and form an independent set.
\end{proposition}
\begin{proof}
Take $r\in\{M,M^3\}$. For each fixed $u$ put $T=\beta_r+u$. Then
\[
 m f(T)\sim2r\ee^{-u},\qquad
 m f_{d-1}(T)=O_d(r/\log m)=o(1).
\]
For $u<0$, choose $0<c<1-\ee^u$ with $c\le1/2$.
Corollary~\ref{cor:fast} gives $\PP(H_r\le T)=o(1)$.
For either sign of $u$, the test stopped at $r$ or at the
budget satisfies
\begin{equation}\label{eq:ymass}
 \frac{Y_0}{m f(T)}\longrightarrow1\ \text{in probability},
 \qquad \E Y_1=o(1).
\end{equation}
Indeed Lemma~\ref{lem:tailtest} with small fixed $c$ bounds each
fixed relative lower deviation by $\exp(-\Omega(r))$.
The expected negative part of the normalized difference from one
therefore vanishes, as it is bounded by one. Lemma~\ref{lem:mean}
then makes the expected positive part vanish as well and gives
the estimate for $Y_1$.

If $H_r>T$, the test stops at a larger index with remaining
budget less than $h_i=O_d(1/r)$. Any vertex then of residual
degree at least two contributes at least $1-o(1)$ to $Y_1$, an
event of probability $o(1)$. In the absence of such vertices,
$Y_0\ge(1-o(1))\,2r$. For $u>0$ this contradicts concentration
in \eqref{eq:ymass} except with probability $o(1)$, giving
\eqref{eq:clock}. Taking $u=-1$ shows that all residuals are at
most one with high probability before reaching $r$ and hence at
$r$ itself.

At index $M^3$, on this last event there are $O_d(M^3)$ edges
with both endpoints active. Each subsequent step removes its
endpoints from the active set. If an existing edge still has
active endpoints at index $j$, the next step touches one of them
with conditional probability at least
\[
 \frac{2(2j+\varepsilon-d)}{\binom{2j+\varepsilon}{2}}
 =\frac2j+O_d(j^{-2}).
\]
There is no double counting since these endpoints are adjacent.
An edge survives from $M^3$ to $M$ with probability
$O_d((M/M^3)^2)$, by multiplying the complementary bounds. A
union bound proves independence at $M$.
\end{proof}

\begin{corollary}\label{cor:saturation}
For fixed $d\ge2$ and $dm$ even, $\PP(\mathcal R_m)\to1$.
\end{corollary}
\begin{proof}
Take $M=\lfloor\log\log m\rfloor$ in
Proposition~\ref{prop:population}. The remaining active
vertices pair off until all are saturated.
\end{proof}

Finer information about the disappearance of low degrees appears in
\cite{hof,sharp}.

\subsection{Small cuts and exceptional exterior histories}\label{sec:small}

Fix $d\ge3$. Partition the vertices into a prescribed $k$-set
$S$ and an exterior of size $m=n-k$. Write $\mathcal B$ for the
event that no edge of $G_n$ crosses this partition. Constants
$K_d$ and $c_d$ in estimates may vary with the degree.

\begin{proposition}\label{prop:cut}
There is a constant $C=C(d)>0$ such that for $k\ge1$ and $m\ge Ck$,
\begin{equation}\label{eq:small}
 \PP(\mathcal B)\le
 \left(\frac{Ck}{m\log^D(m/k)}\right)^k .
\end{equation}
\end{proposition}

\begin{proof}
Until the first crossing, choose the class of the next pair
(internal, exterior or crossing) in proportion to the eligible
counts and then choose a pair uniformly within the class.
We can sample an ordinary exterior run in advance, revealing its
next edge whenever the exterior class is chosen. This works since
an internal step leaves the exterior choices unchanged. Conditioning
on survival of the cut can bias the sampled run.

\smallskip\noindent\emph{A penalty for fast exterior histories.}
Use $i,A_i,F_i,h_i,H_i$ for the exterior chain, started at
$i_0=\lfloor dm/2\rfloor$. Put
\[
 I=100d^2k,\qquad a_i=\tfrac54\log(i/I),\qquad
 y=\log\frac{m\log^D(m/k)}{Bk}
\]
where $B=B(d)$ will be large. Assume $m/k$ sufficiently large,
so $i_0\ge I$ and $y\ge \tfrac12\log(m/k)$. For the current
exterior graph $J$ at index $i\ge I$ and a real variable $x$, let
\[
 W_i(J,x)=1+\sum_{j=I}^i \E_J\big[
   \one_{\{U_j>0\}}\ee^{2k U_j}\big],\qquad
 U_j=x-\sum_{l=j+1}^i h_l-a_j .
\]
The expectation concerns just the evolution of the exterior from
$J$ to index $j$. Write $B_i=(2k)^{-1}\log W_i$, with its
arguments understood. Then $B_i\ge\max(0,x-a_i)$. For $i>I$,
the average of $W_{i-1}(J',x-h_i)$ over the exterior successors
$J'$ is at most $W_i(J,x)$. This follows by dropping the $j=i$
summand.

At the empty exterior $J_0$ we have
\begin{equation}\label{eq:uniform}
 W_{i_0}(J_0,y)\le K_d .
\end{equation}
Indeed, for $0\le t\le y$,
\[
 \frac{f(t)}{f(y)}\ge c_d\exp\big(\tfrac45(y-t)\big).
\]
This follows by comparing the polynomials in the definition of
$f$, since $(1+y)^D\le K_d(1+t)^D\exp((y-t)/5)$.
Also $mf(y)\ge m\ee^{-y}y^D/D!\ge c_d B I$.
If $U_j>0$ and $b\le U_j<b+1$ for an integer $b\ge0$, then
$H_j\le T=y-a_j-b$. For $T\ge0$,
\[
 mf(T)\ge c_d B j\exp(4b/5).
\]
Corollary~\ref{cor:fast} with $c=1/2$ bounds the probability by
$\exp(-c'_d B j\exp(4b/5))$ upon increasing $B$. For $T<0$
it is zero. Even after multiplication by $\exp(2k(b+1))$ the
bounds sum geometrically over $b\ge0$ and $j\ge I$, since
$\exp(4b/5)\ge1+4b/5$ and $j\ge k$. This proves
\eqref{eq:uniform}.

\smallskip\noindent\emph{The cost of internal steps.}
For the current graph on $S$ write $\kappa$ for its deficit
divided by $d$. At least $\kappa$ vertices of $S$ are active.
Set
\[
 w_i=\frac{k^2}{i^2}(i/I)^{5/6},\qquad
 R_i=C'_d\frac{k^2}{I}\big(1-(I/i)^{1/6}\big),\qquad
 \Phi_i=\exp\big(R_i+\kappa(B_i-x)\big).
\]
For $i>I$,
$R_i-R_{i-1}\ge C'_d w_i/6$, by integration of the decreasing
derivative. Decrease $x$ by $h_i$ on each exterior step and keep
it fixed on internal steps.

We claim that $\Phi_i$ bounds the probability of avoiding a
crossing through index $I$, including all the intervening
internal steps. At $I$ it is at least one. At index $i>I$ an
internal step decreases $\kappa$ by $2/d$, so multiplies $\Phi_i$
by at most
\[
 \exp(2a_i/d)\le(i/I)^{5/6}.
\]
Its probability is at most $d^2k^2/i^2$ by \eqref{eq:counts}.
Thus the internal contribution to the next expected value is
at most $d^2 w_i\Phi_i$. A crossing has value zero.
An exterior step has probability at most
\[
 \frac{F_i}{F_i+\kappa A_i}
 \le\exp\big(-\kappa h_i+C''_d k^2/i^2\big).
\]
Here $\log(1+u)\ge u-u^2/2$ for $u\ge0$, and the difference
$h_i-\delta_i=4\delta_i^2$ is $O_d(i^{-2})$.
By concavity of $w\mapsto w^{\kappa/(2k)}$ the exterior average
of $\exp(\kappa B_{i-1})$ at $x-h_i$ is at most
$\exp(\kappa B_i)$. The change in $x$ cancels the term
$-\kappa h_i$. Choose $C'_d$ so $C'_d/6\ge C''_d+2d^2$.
The exterior contribution is at most $\exp(-2d^2w_i)\Phi_i$.
Since $d^2w_i\le d^2k^2/I^2\le1/2$, the sum is at most $\Phi_i$.
Induction on the total remaining deficit proves the claim.

Initially $\kappa=k$ and $x=y$. Since $R_i=O_d(k)$, our bound
is $\exp(O_d(k)-ky)\sqrt{W_{i_0}(J_0,y)}$.
Equation~\eqref{eq:uniform} gives \eqref{eq:small}.
\end{proof}

\subsubsection{Isolating the dominant histories}
Fix $k$ and let $M\ge I$ tend to infinity. Requiring an internal
step before the exterior reaches $M$ reduces the upper bound on
$\PP(\mathcal B)$ to
\begin{equation}\label{eq:weight}
 (R_{i_0}-R_M)\Phi_{i_0}=O_{d,k}(M^{-1/6}Z_n^{-k}).
\end{equation}
In fact, before the first internal step use
$(R_i-R_M)\Phi_i$ in the induction above. It is zero at $M$.
At $i>M$ the exterior contribution is at most
$(R_{i-1}-R_M)\Phi_i$, and the contribution of the first
internal edge, followed by the original bound, is at most
$d^2 w_i\Phi_i$. This proves \eqref{eq:weight}.

Conditional on the presampled exterior prefix through $M$, the
probability of reaching this index with neither a crossing nor an
internal step is
\begin{equation}\label{eq:untouched}
 \prod_{i>M}\frac{F_i}{F_i+k A_i+\binom k2}
   =\exp\big(-kH_M+O_{d,k}(1/M)\big).
\end{equation}
The error follows from \eqref{eq:counts} by summing
$O_{d,k}(i^{-2})$.
The probability of keeping the cut empty thereafter
is at most $\Phi_M$ with $x=y-H_M$ and $\kappa=k$. Thus the joint
probability, for this exterior history, is bounded above by
\[
 K_{d,k} Z_n^{-k} \sqrt{W_M(J_M,y-H_M)} .
\]
Under the ordinary exterior law, $\E W_M$ is bounded by
\eqref{eq:uniform} and iteration of the one-step inequality for
$W_i$. For any exterior event $A$ measurable through $M$ and
any $\delta>0$,
\[
 \E[\one_A\sqrt{W_M}]\le\delta\E W_M+\PP(A)/(4\delta).
\]
Thus if $\PP(A)=o(1)$, its contribution to the empty cut
probability is $o(Z_n^{-k})$ by first taking $n\to\infty$
and then $\delta\downarrow0$. Measurability through $M$ leaves
the subsequent competition for partners unconditioned.

\subsubsection{Summation over sizes}
By $\binom nk\le(\ee n/k)^k$, the expected number of empty
cuts with a designated side of size $k\le\eta n$ is at most
$(K_d/\log^D(n/k))^k$, for $\eta>0$ sufficiently small.
Choose $\eta$ so the base is at most $1/2$ throughout. For any
fixed $r\ge1$ the expected number with $r\le k\le\eta n$ is
\begin{equation}\label{eq:smallrange}
 O_{d,r}((\log n)^{-rD}).
\end{equation}
For $k\le\sqrt n$ sum with base $2^D K_d/(\log n)^D$.
Above $\sqrt n$ sum the geometric bound with base $1/2$.

\subsection{A terminal recurrence and rational bounds}\label{sec:terminal}

Fix a labeled $d$-regular target $F$ on $k$ vertices with edge set
$E$. For a set $U\subseteq E$ of edges still to be added, let $a(U)$
count the vertices incident to $U$ and put $e=|U|$. Let $z(U)$ be the
number of pairs in this support that are absent from $E\setminus U$.
In addition to the $e$ required edges, this counts any nonedges of
the target whose endpoints are still active. Put
\[
 b_j=j(2j-1),\qquad D_U(j)=b_j+2ja(U)+z(U).
\]
Define $P_\varnothing(j)=1$ for $j\ge0$. For $U\ne\varnothing$ use
\begin{equation}\label{eq:rec}
 D_U(j)P_U(j)=b_jP_U(j-1)+\sum_{p\in U}P_{U\setminus\{p\}}(j),
\end{equation}
omitting the first term at $j=0$. These rational numbers are
strictly positive by induction on $e+j$ since $z(U)\ge e$.
In particular $P_U(0)=1$ for a clique target.

\begin{lemma}\label{lem:identity}
Suppose a simple partial graph of maximum degree at most $d$
has induced edge set $E\setminus U$ on the prescribed side,
no crossing, and exactly $2j$ active vertices outside. Suppose
the latter have residual degree one and are pairwise nonadjacent.
The probability of realizing $[F]$ and regularity after $e+j$
further steps is $P_U(j)$.
\end{lemma}
\begin{proof}
The active vertices inside are exactly the support of $U$.
There are $b_j$ exterior choices, each removing its endpoints
from the active set, and $2ja(U)$ crossing choices, each fatal.
Among the $z(U)$ internal choices, precisely those in $U$
can succeed. After any such choice the state has $U$ replaced
by $U\setminus\{p\}$. If $U=\varnothing$, the exterior vertices
match among themselves. Induct on $e+j$.
\end{proof}

For the remainder of this recurrence analysis take $d\ge3$ and $k\ge1$.
For $j,r,h\ge0$ set
\[
 R_h(j,r)=\prod_{l=1}^r(2j+h+l),\qquad r_e=\lceil2e/d\rceil,
 \qquad Q_U(j)=R_k(j,r_e)P_U(j).
\]
Write $G(j)=R_0(j,k)P_E(j)$. For a fixed integer $J\ge1$ and
$e>0$ define
\[
 \lambda_e(J)=
 \begin{cases}
  1/(2J+1),&r_e=r_{e-1},\\
  (2J+2+k+r_e)/(2J+1),&r_e=r_{e-1}+1 .
 \end{cases}
\]
For $j\ge J$ define recursively
\begin{align*}
 A_U(j)&=\frac{Q_U(j)}{j}+
             \lambda_e(J)\sum_{p\in U}A_{U\setminus\{p\}}(j),\\
 B_J(j)&=\tfrac12\sum_{p\in E}A_{E\setminus\{p\}}(j).
\end{align*}
Here $A_\varnothing(j)=1/j$, and the dependence of $A_U$
on $J$ is suppressed.

\begin{proposition}\label{prop:tail}
The limit $L_F=\lim_{j\to\infty}j^kP_E(j)$ exists and lies in
$(0,\infty)$. For $J\ge1$,
\[
 G(J)<2^k L_F\le G(J)+B_J(J),\qquad \lim_{J\to\infty} B_J(J)=0 .
\]
\end{proposition}
\begin{proof}
Write $C(t)=t(t-1)/2$. By the degree bound on the missing edges,
$r_e\le a(U)\le k$. For $j\ge1$ and $h\ge r$,
\begin{equation}\label{eq:rise}
 \frac{R_h(j,r)}{R_h(j-1,r)}
  =\frac{C(2j+h+r)}{C(2j+h)}
  =1+\frac{r(4j+2h+r-1)}{(2j+h)(2j+h-1)}
  \le 1+\frac{2jr}{b_j}.
\end{equation}
The last inequality follows by multiplying out. With $h=k,r=r_e$
the right side is at most $D_U(j)/b_j$. Since $r_e-r_{e-1}$ is
zero or one,
\[
 \frac{R_k(j,r_e)}{b_jR_k(j,r_{e-1})}\le\frac{\lambda_e(J)}j
 \qquad (j>J).
\]
Multiplying \eqref{eq:rec} by the normalizing factor gives
\[
 Q_U(j)-Q_U(j-1)\le
 \frac{\lambda_e(J)}j\sum_{p\in U}Q_{U\setminus\{p\}}(j).
\]
Consequently
\begin{equation}\label{eq:allow}
 A_U(j-1)-A_U(j)\ge\frac{Q_U(j)}{j(j-1)}.
\end{equation}
Indeed, in the difference of the first terms defining $A_U$,
the loss from $Q_U(j)-Q_U(j-1)$ is divided by $j-1$ and is covered
by the differences for smaller sets, by induction from the empty set.

At $U=E$ we have $D_E(j)=C(2j+k)$. Hence for $j\ge1$
\begin{equation}\label{eq:gain}
 G(j)-G(j-1)=\frac{S(j)}{D_E(j)}>0,\qquad
 S(j)=R_0(j,k)\sum_{p\in E}P_{E\setminus\{p\}}(j).
\end{equation}
Every set $E\setminus\{p\}$ still has $r_{|E|-1}=k$, as $d\ge3$.
Thus $S(j)$ is at most the sum of their $Q$ values. Since
$D_E(j)\ge2j(j-1)$, inequality \eqref{eq:allow} makes
$G(j)+B_J(j)$ nonincreasing for $j\ge J$. This proves the
existence and the bounds, using $R_0(j,k)/j^k\to2^k$.

Finally $Q_U(j)/j\to0$ by induction on $e$. For the empty set it
is $1/j$. With $J=1$, the upper bound on successive increments is
$o(1)$ by induction, which suffices by averaging and nonnegativity.
The $\lambda_e(J)$ are bounded uniformly in $J$ for fixed $F$.
Thus the finite recursion for $A$ gives $B_J(J)\to0$.
\end{proof}

\begin{corollary}\label{cor:clique}
For $k=d+1$, $2^k L_{K_k}>k!$.
\end{corollary}
\begin{proof}
For a clique target $G(0)=k!$, so use \eqref{eq:gain}.
\end{proof}

\begin{proposition}\label{prop:correction}
For $J\ge0$,
\[
 G(J)+\frac{S(J)}{2J+k+1}<2^k L_F.
\]
\end{proposition}
\begin{proof}
For all $U$, $D_U(j)\le C(2j+k)$. Thus $R_0(j,k)P_U(j)$ is
nondecreasing, by \eqref{eq:rec} and the first equality in
\eqref{eq:rise}, which holds for any $h\ge0$. In particular
$S(j)\ge S(J)$ for $j>J$. Sum \eqref{eq:gain} using
\[
 \frac{1}{D_E(j)}>
 \frac1{2j+k-1}-\frac1{2j+k+1}.\qedhere
\]
\end{proof}

\subsubsection{Computing the constants}
For $s=d+1$ set $C_d=[2D!]^s L_{K_s}/s!$. The bounds give
\[
\begin{array}{rcrcl}
61654.2427 &<& C_4 &<& 61654.2434,\\
2761926236 &<& C_5 &<& 2761926296 .
\end{array}
\]
For $C_3$ see Section~\ref{sec:cubic}. For $C_4,C_5$ and the
cubic component ratios the following procedure
uses only integer arithmetic. Group sets $U$ in increasing order
of $e$ by the tuple consisting of $e,a(U),z(U)$ and the multiset
of classes of $U\setminus\{p\}$, $p\in U$. The probabilities in
\eqref{eq:rec} agree within classes by induction. At each
$j=0,\ldots,100000$ evaluate \eqref{eq:rec} in this order. For
lower bounds replace each division by a rounding down to a
multiple of $2^{-256}$, and for upper bounds round up. The
coefficients are nonnegative. Use the resulting bounds at
$J=100000$ in Propositions~\ref{prop:tail} and~\ref{prop:correction}
with exact rational operations. The accompanying
\texttt{checks/bounds.py} implements this calculation.

\subsection{The leading terms}\label{sec:assembly}

\begin{lemma}\label{lem:tiny}
Fix $d\ge1$ and $1\le k\le d$. In a simple partial graph of
maximum degree $d$ or less, suppose a $k$-set has no edges to
the exterior, where the active vertices are $2j$ pairwise
nonadjacent vertices of residual degree one. For every horizon
at least half the total deficit rounded down, the probability of
finishing with this cut empty is
\begin{equation}\label{eq:tinyproduct}
 p_k(j)=\prod_{i=1}^j\frac{2i-1}{2i-1+2k}
       =\prod_{l=1}^k\frac{2l-1}{2j+2l-1}.
\end{equation}
On success the set forms $K_k$ and the exterior is regular.
\end{lemma}
\begin{proof}
Until a crossing, every vertex of the set stays active since
$k-1<d$. Skip internal choices. At index $i>0$ the remaining
choices comprise $i(2i-1)$ exterior pairs and $2ik$ crossings,
unaffected by the skipped choices. At $i=0$ all missing
internal edges are added. The second product follows by cancellation.
\end{proof}

\begin{corollary}\label{cor:smalllimit}
For fixed $k$,
$\lim_{j\to\infty}(2j)^k p_k(j)=(2k-1)!!$.
\end{corollary}
\begin{proof}
Multiply every factor of the second product in \eqref{eq:tinyproduct}
by $2j$ and take limits.
\end{proof}

\begin{corollary}\label{cor:smalllower}
Fix $1\le k\le d$. For all sufficiently large $n$ with $d(n-k)$
even, the probability of finishing with a $K_k$ component and
a regular exterior is at least $c_{d,k}(\log n)^{-kD}$ for some
$c_{d,k}>0$.
\end{corollary}
\begin{proof}
Reserve a $k$-set by Lemma~\ref{lem:reservation}. On its reservation
event the exterior has no active vertices. Apply Lemma~\ref{lem:tiny}
with $j=0$ and sum the mutually exclusive reservation probabilities
over locations.
\end{proof}

\subsubsection{From the exterior to the terminal recurrence}
Suppose $d\ge3$, $k\ge1$ is fixed and $dm$ is even, with
$m=n-k$. Consider a terminal event requiring that a prescribed
$k$-set be separated from the exterior. Suppose its conditional
probability is $q(j)$ whenever the prescribed set is untouched,
there are $2j$ active exterior vertices, all of residual degree
one, and these form an independent set. Suppose further
$j^k q(j)\to L>0$. We show that the event has probability
\begin{equation}\label{eq:transfer}
 (1+o(1))[2D!]^k L Z_n^{-k}.
\end{equation}

Take $M=\lfloor\log\log m\rfloor$ in
Proposition~\ref{prop:population}. Restrict the exterior history
through index $M$ to $|H_M-\beta_M|\le\varepsilon_m$ and to the
specified active set condition with $j=M$. One can take
$\varepsilon_m\downarrow0$ slowly enough that the restrictions
hold with probability tending to one. The estimates following
Proposition~\ref{prop:cut} show that histories failing these
restrictions, or with an internal edge before the exterior
reaches $M$, contribute only $o(Z_n^{-k})$.

Conditionally on a restricted exterior history through $M$, the
probability of reaching $M$ with the $k$ vertices still
untouched is asymptotic, uniformly, to
\[
 \ee^{-k\beta_M}\sim(2D!\,M/Z_n)^k
\]
by \eqref{eq:untouched}. Subsequent choices are fresh.
Multiplying by $q(M)\sim L M^{-k}$ proves \eqref{eq:transfer}.

\begin{proof}[Proof of Theorem~\ref{main:components}]
For a regular target $F$, the parity of $dk$ is even, so $dn$
even gives the required exterior parity. By Lemma~\ref{lem:identity}
and Proposition~\ref{prop:tail}, $q(j)=P_{E(F)}(j)$ and $L=L_F$.
In \eqref{eq:transfer} the upper estimate for rare histories
uses Corollary~\ref{cor:fast} through \eqref{eq:uniform}, and
Proposition~\ref{prop:population} gives the typical state needed
for this recurrence.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:tiny}]
By Lemma~\ref{lem:tiny} and Corollary~\ref{cor:smalllimit},
$q(j)=p_k(j)$ and $L=(2k-1)!!/2^k$. Even when $dk$ is odd, $dm$ is
even by hypothesis. Hence Corollary~\ref{cor:fast} and
Proposition~\ref{prop:population} apply to the exterior through
$M$, giving \eqref{eq:transfer}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:mixed}]
By connectedness, two occurrences of the prescribed component
types are disjoint unless they have the same vertex set. In
the latter case they have the same type. Thus on a regular finish
the number of injections of the labeled union $F$ realizing
$[F]$ is exactly
\[
 \prod_i \fall{X_i}{r_i} |\Aut F_i|^{r_i}.
\]
Indeed choose the components in order within each type, then
an isomorphism from each labeled copy onto its chosen component.
Conversely, the restriction to each copy recovers these choices.
Sum \eqref{eq:prescribed} from Theorem~\ref{main:components}
over the $\fall nk\sim n^k$ injections and use
Corollary~\ref{cor:saturation}.
\end{proof}

Equation~\eqref{eq:prescribed} proves Theorem~\ref{ext:shape}
with $b_F=[2D!]^k L_F$. Proposition~\ref{prop:tail} gives
converging rational bounds for $L_F$.

\section{The asymptotic probability of disconnection}\label{sec:law}
To prove Theorem~\ref{ext:law} we compare the contribution of
the smallest possible component with that of all larger splits.
We treat regular finishes and unrestricted finishes together.

\subsection{Disconnection with and without regularity}
The smallest possible component has order $d+1$ on a regular
finish. Without conditioning, a single vertex or a single edge
can form an entire component, depending on parity.

\begin{theorem}\label{main:disconnection}
For $d\ge3$ put $s=d+1$, $D=d-1$. The constants $L_F$ of
Theorem~\ref{main:components} give
$C_d=[2D!]^s L_{K_s}/s!>(D!)^s$. Along $dn$ even,
\begin{equation}\label{eq:conditional}
 \PP(\D\mid\Rn)\sim C_d(\log n)^{-sD}.
\end{equation}
Given $\D\cap\Rn$, with probability tending to one $G_n$ consists of
$K_s$ and a connected remainder. Without conditioning, put $a=1$ when
$d(n-1)$ is even and $a=2$ otherwise. Then
\begin{equation}\label{eq:unconditional}
 \PP(\D)\sim \frac{(2a-1)!!}{a!}
           \left(\frac{D!}{(\log n)^D}\right)^a .
\end{equation}
Given $\D$, with probability tending to one $G_n$ consists of
$K_a$ and a connected $d$-regular remainder.
\end{theorem}

Conditioning matters. Without it, the cubic probability is
asymptotic to $6/(\log n)^4$ for even $n$, typically due to an
isolated edge. A triangle beside a cubic remainder, suggested in
\cite[p.~68]{connected}, is impossible at even orders by parity.
For odd $n$ the leading term is $2/(\log n)^2$, due to an isolated
vertex. The isolated-vertex probability follows from the sharp
analysis of saturation in \cite[Theorem~1.2, Claim~7.1 and (7.3),
preprint]{sharp}. The cut estimates below show that disconnection
without an isolated vertex has smaller order in this case.

\subsection{Cuts with both sides of linear order}\label{sec:large}

\begin{proposition}\label{prop:macro}
Fix $d\ge3$ and $\eta>0$. There is $c>0$ such that for all
sufficiently large $n$,
\begin{equation}\label{eq:large}
 \PP(\exists\text{ an empty cut with both sides of size at least }\eta n)
 \le \ee^{-cn}.
\end{equation}
\end{proposition}

\begin{proof}
Suppose $\eta\le1/2$. We use both orders of each proposed edge.
We first compare the endpoint sequence to a simpler sampling
rule. Within a block of consecutive steps this rule allows the
endpoints to be permuted arbitrarily.

\smallskip\noindent\emph{Comparison of sampling rules.}
Take a positive integer $b$ and an integer $W\ge100d^2$, both
fixed as $n$ grows. Run
\[
 L=\lfloor dn/2\rfloor-dW
\]
steps. By \eqref{eq:counts} the process reaches this length.
An empty cut in the terminal graph is empty in this prefix.
The endpoint word has $2L$ positions grouped into consecutive
pairs. Partition the pairs into blocks of $b$ pairs, with a
possibly shorter final block.

For a partially sampled word, call a vertex available if it
has been used fewer than $d$ times. In each block the auxiliary
rule samples all positions independently and uniformly from
the vertices available at the start of that block. Discard
any word as soon as some vertex appears more than $d$ times.
This defines a measure of mass at most one. We call the discarded
histories failures.

For any fixed $\delta>0$, $W$ can be chosen after $b$ so the
probability of any valid original word is at most $\ee^{\delta n}$
times its auxiliary mass. Indeed, at the beginning of a pair let
$A$ denote the number available. At least $2dW$ units of deficit
remain, so $A\ge2W$. At most $A+2b$ vertices were available at
block start, and the original process has at least $A(A-d)$
ordered choices. The likelihood ratio for this pair is at most
\[
 \frac{(A+2b)^2}{A(A-d)}\le\ee^{\delta/d}
\]
for sufficiently large $W$. Multiply over the pairs.

\smallskip\noindent\emph{A fixed binary word.}
An assignment of vertices to the sides of a cut induces a
binary word $\chi$ on the endpoint positions. All occurrences
of each vertex must have the same color, a requirement we call
consistency. Each side of a cut under consideration occupies at
least $d\eta n-2dW-1\ge\eta n$ positions in a surviving word,
since the unused capacity is at most $2dW+1$.

For any fixed binary word with at least $\eta n$ positions of
each color, we claim that consistency has auxiliary mass at most
$\ee^{-c_0 n}$, with $c_0>0$ depending only on $d,\eta$.
Test consistency through position
$J=2L-\lfloor\eta n/4\rfloor$. Throughout this test the sampling
set has size at least $n/\rho$ for $\rho=8d/\eta$, since each
available vertex at block start accounts for at most $d$ units
of remaining capacity. Put $Z=\exp(-2\rho d)$ and take
\[
 0<\alpha\le\min(\eta/4,Z/(4\rho)),\qquad
 r=\lfloor\alpha n\rfloor .
\]
Interchange colors if necessary so at least half of the first
$r$ positions are red. A witness is a vertex that has occurred
just once so far, at a red position among these first $r$.
A witness remains available until its next occurrence.

After the first $r$ positions use backward induction on the
remaining positions through $J$. Given a consistent prefix with
$h$ witnesses, the success probability is at most $z^h$,
where $z=1$ at the end. From right to left update $z$ by
\[
 z\longmapsto
 \begin{cases}
 z+(\rho/n)(1-z), &\text{red},\\
 z(1-1/n),&\text{blue}.
 \end{cases}
\]
Indeed, a red draw hits a witness with probability at most
$h\rho/n$ and can remove only one. Its expected contribution
is at most
$z^h(1+h(\rho/n)(1-z)/z)\le(z+(\rho/n)(1-z))^h$.
A blue hit violates consistency and has probability at least
$h/n$. Use $1-h/n\le(1-1/n)^h$. Failures due to overuse only
decrease the expectations.

The resulting $z$ at position $r$ satisfies
\[
 z\ge(1-\rho/n)^{dn}\ge Z,\qquad 1-z\ge(\eta/2)Z
\]
for large $n$. For the second bound, each of the at least
$\eta n/2$ blue positions after $r$ through $J$ contributes
$1/n$ to the affine recursion for $1-z$, subsequently multiplied
by factors at least $1-\rho/n$.

Keep this $z$ fixed through the initial portion. On successful
prefixes blue positions cannot remove a witness. At a red
position a fresh vertex multiplies $z^h$ by $z$, while any
repeat costs a factor at most $1/z$. There are at most $r$
vertices seen so far, so the expected multiplier, counting
failures as zero, is at most
\[
 z+\alpha\rho(1/z-z)\le (1+z)/2\le 1-\eta Z/4 .
\]
Multiplication over at least $r/2$ red positions proves the claim.

\smallskip\noindent\emph{Counting binary words and cuts.}
For a binary word $\chi$, let $\mathcal C(\chi)$ be the class
of words with the same number of red positions in each block.
There are at most $(2b+1)^{L/b+1}$ classes. Fix $0<\beta<c_0$.
The total mass of consistency with any word in a class of size
below $\ee^{\beta n}$, subject to the side size requirement, is
at most
\[
 (2b+1)^{L/b+1}\exp\bigl(- (c_0-\beta)n\bigr).
\]

It remains to consider large classes. The auxiliary word law
is invariant under permutations within each block. Indeed the
completed block counts determine the sampling set for the next
block, and the test for overuse is equivalent to a test of the
total counts. Fix a surviving vertex word and apply independent
uniform permutations within blocks. A fixed cut induces a word
uniform in its class, of size $N$ say. At most $\sqrt N$ words
in the class have each pair monochromatic. Given two such
words, take the first position of each pair from the first
word and the second from the second. The result remains in the
class and recovers both words.

To bound the number of cuts in a class, assign distinct visit
numbers from $1,\ldots,d$ to the occurrences of each vertex
in the fixed word. Within-block ties can be resolved arbitrarily.
Refine the class by recording red counts in each block for
each visit number. There are at most $(2b+1)^{d(L/b+1)}$
possible records overall. If $a$ cuts give one record, then
\[
 a^d\le N\,2^{dn-2L}.
\]
Indeed, take an ordered list of $d$ such cuts, allowing repetitions.
Use the $j$th cut to color every position with visit number $j$.
The resulting word remains in the class since the record is
common. For each missing visit record the color of the
corresponding vertex under the corresponding cut. The combined
word and these extra bits determine the entire list.

For $N\ge\ee^{\beta n}$ the probability that some cut with the
given record works is consequently at most
\[
 a/\sqrt N\le 2^{(2dW+1)/d}\exp(-\beta n/6),
\]
since $1/d-1/2\le-1/6$. Sum over records and average over the
auxiliary word. Taking $b$ large gives exponential decay in
both class ranges, with rates independent of $W$. Take $\delta$
smaller than these rates and then choose $W$ for the likelihood
comparison. This proves \eqref{eq:large}.
\end{proof}

The block permutation argument uses only the counts of unused
visits and the order of the endpoints. A switching argument on matchings
for expansion and connectivity after vertex deletion appears in
\cite{connectivity}.

\subsection{The vertices outside the largest component}
Let $J_n$ be the number of vertices outside a largest component.
On $J_n=k<n/2$ this component is unique. Give the remaining
vertices a uniform independent labeling by $1,\ldots,k$ and
denote their graph by $Y_n$. Write $\mathcal F_{d,k}$ for the
set of all simple $d$-regular graphs with these labels, and put
\[
 A_F=\frac{[2D!]^k L_F}{k!},\qquad
 A_{d,k}=\sum_{F\in\mathcal F_{d,k}} A_F.
\]

\begin{theorem}\label{main:outside}
Let $d\ge3$ and $k\ge1$ be fixed. For $n\ge4k$ and
$\PP(\Rn)>0$, the probabilities of the labeled outcomes sum
to $\PP(J_n=k\mid\Rn)$. Along $dn$ even,
\begin{align*}
 (\log n)^{kD}\,\PP(J_n=k,\ Y_n=F\mid\Rn)&\longrightarrow A_F
                   &&(F\in\mathcal F_{d,k}),\\
 (\log n)^{kD}\,\PP(J_n=k\mid\Rn)&\longrightarrow A_{d,k},\\
 (\log n)^{kD}\,\PP(J_n\ge k\mid\Rn)&\longrightarrow A_{d,k}.
\end{align*}
\end{theorem}

When $\mathcal F_{d,k}$ is empty the tail is
$o((\log n)^{-kD})$. Otherwise the constants give the entire
limiting distribution under tail conditioning.

\subsection{Controlling larger splits}
For $k\ge1$, let $N_k$ be the number of $k$-sets whose cuts
are empty. For sufficiently small fixed $\eta>0$, put
\[
 M_k=\sum_{k<j\le\eta n}N_j+
  \one_{\{\text{an empty cut has both sides of size at least }\eta n\}} .
\]
By \eqref{eq:smallrange} and Proposition~\ref{prop:macro},
\begin{equation}\label{eq:medium}
 \E M_k=O_{d,k}((\log n)^{-(k+1)D}).
\end{equation}
The following deterministic observations will let us use this
first moment even when a graph has many small components.

First, if $J_n\ge k$ and $4k\le n$ then some empty cut has
a side of size between $k$ and $n/2$. If the largest component
exceeds $n/2$, take its complement. Otherwise take a component
in the desired range, or, if all are smaller, accumulate
components until reaching $k$. The result has size at most
$2k-2$. The same argument applies with $k+1$ in place of $k$
since $2k\le n/2$. Conversely, if a $k$-set is separated and
$k\le n/2$ then $J_n\ge k$. On $J_n=k$ with $n\ge4k$ there is
a unique such set, the complement of the largest component.

Second, for $2k\le\eta n$,
\begin{equation}\label{eq:multiplicity}
 N_k\le 1+2^k M_k.
\end{equation}
If $N_k>0$, fix one separated $k$-set $S$. Every other such
set $T$ gives a separated set $S\cup T$ of size between $k+1$
and $2k$. The union and $T\cap S$ determine $T$.

\begin{proof}[Proof of Theorem~\ref{main:outside}]
For a fixed $F\in\mathcal F_{d,k}$ count all injections realizing
$[F]$ on a regular finish and divide by $k!$. Denote this
random variable by $U_F$, set to zero on failure of regularity.
Theorem~\ref{main:components} gives
\[
 \E U_F\sim A_F(\log n)^{-kD}.
\]
Moreover $\sum_F U_F=\one_{\Rn} N_k$, since each separated set
on a regular finish admits $k!$ labelings. On $J_n=k$ and
$\Rn$, $U_F$ is the probability of the labeled outcome $F$
given the graph. This proves the finite normalization. On
$J_n<k$ it is zero. When $J_n>k$, we have $M_k\ge1$, so
\eqref{eq:multiplicity} gives $U_F\le(1+2^k)M_k$. By the cut estimates of Propositions~\ref{prop:cut}
and~\ref{prop:macro} combined in \eqref{eq:medium}, replacing
$\E U_F$ by $\PP(J_n=k,Y_n=F,\Rn)$ costs $O((\log n)^{-(k+1)D})$. Sum over $F$ and use
$\PP(J_n>k)\le\E M_k$. Division by $\PP(\Rn)$ using
Corollary~\ref{cor:saturation} proves all the limits.
\end{proof}

\begin{corollary}\label{cor:conditional}
Fix $d\ge3$ and $k\ge1$ with $\mathcal F_{d,k}\ne\varnothing$.
Along $dn$ even, the event $\Rn\cap\{J_n\ge k\}$ has positive
probability for all sufficiently large $n$. Given this event,
$J_n=k$ with probability tending to one and
\[
 \PP(J_n=k,\ Y_n=F\mid\Rn,\ J_n\ge k)
 \longrightarrow \frac{L_F}{\sum_{H\in\mathcal F_{d,k}}L_H}
 \qquad(F\in\mathcal F_{d,k}).
\]
\end{corollary}
\begin{proof}
There are arbitrarily large admissible orders, since every even
$n$ qualifies. Use Corollary~\ref{cor:saturation} for positivity
of $\PP(\Rn)$ and divide the limits in Theorem~\ref{main:outside}
by the last one, whose constant is strictly positive.
\end{proof}

\subsection{The smallest possible component}

\begin{proof}[Proof of Theorem~\ref{main:disconnection}]
At a regular finish, every component has size at least $s=d+1$
and the only possibility at size $s$ is $K_s$. By
Theorem~\ref{main:components} and Corollary~\ref{cor:saturation}
its expected count conditional on regularity is asymptotic to
$C_d(\log n)^{-sD}$. The strict inequality follows from
Corollary~\ref{cor:clique}. Each regular disconnection without
a component of size $s$ forces $M_s\ge1$. If such a component
has disconnected exterior we again have $M_s\ge1$, by taking
a smaller component of the exterior, and adjoining the first
clique if necessary. On this exceptional event \eqref{eq:multiplicity}
bounds the entire count by $(1+2^s)M_s$. By Propositions~\ref{prop:cut}
and~\ref{prop:macro}, the expectation of this upper bound is
$O((\log n)^{-(s+1)D})$ as in \eqref{eq:medium}.
This gives both the conditional probability and the description
of the exceptional graph.

Without conditioning, every component of size at most $d$ is
a clique with a regular exterior by terminality. Thus the
smallest possible order is at least $a$ by parity. Distinct
locations for a $K_a$ component are mutually exclusive, since
all active vertices are pairwise adjacent. Summing
Proposition~\ref{prop:tiny} over these locations gives the leading
term in \eqref{eq:unconditional}. A disconnection without
$K_a$, or a $K_a$ with disconnected exterior, forces $M_a\ge1$.
Its probability is negligible by \eqref{eq:medium}.
\end{proof}

Since $sD=d^2-1$ and $C_d=b_{K_s}/s!$, the conditional formula
gives the first assertion of Theorem~\ref{ext:law}. For $d=3$
and even $n$ we have $a=2$ and $D=2$. Substitution into
\eqref{eq:unconditional} gives the remaining assertion.

\subsection{Cubic examples}

The constants in \eqref{eq:mixed} need not factor over components.
For cubic graphs, writing $X$ for the number of $K_4$ components,
\[
 0.01826307<
 \lim_{n\to\infty}\frac{\E[\fall X2\mid\Rn]}{\E[X\mid\Rn]^2}
 <0.01826309.
\]
Conditional on regularity and the presence of a component of order
six, the probability of a triangular prism tends to a number in
$(0.87027675,0.87027677)$.

The limiting normalized second factorial moment is $L_{K_4\sqcup K_4}/L_{K_4}^2$
by \eqref{eq:mixed}. A simple cubic graph of order six has
complement a six-cycle or two triangles. Thus it is a triangular
prism $P$ or $K_{3,3}$, with automorphism group of order $12$
or $72$, respectively. By Corollary~\ref{cor:conditional}, conditional
on regularity and $J_n\ge6$ the probability of a prism tends to
\[
 \frac{6 L_P}{6 L_P + L_{K_{3,3}}}.
\]
The same limit holds conditioning on regularity and the presence
of a component of order six. This event requires $J_n\ge6$
for large $n$. Conversely, when $J_n=6$ the exterior cannot split
since every cubic component has at least four vertices. The case
$J_n>6$ is negligible by Theorem~\ref{main:outside}.
Substitution of the rational bounds of Section~\ref{sec:terminal}
gives the numerical intervals.

\section{The edge order under conditioning}\label{sec:order}

To prove Theorem~\ref{ext:order} we first keep the vertex set
of the small component fixed. The recurrence separates the
times of its edges from the order of the exterior edges. We can
then average over the possible locations of the clique.

\subsection{Conditional edge order}\label{sec:schedules}
Keep the chronological list of accepted edges. On
$\mathcal A_F=[F]\cap\Rn$ each edge lies either inside the
prescribed set or in its exterior of order $m=n-k$. Let $W$ be
the exterior list. For each internal edge $p$, let its \emph{rank}
$j$ be the number of exterior edges strictly after it. The internal
\emph{schedule} $\Sigma$ is the list of pairs $(j,p)$ in order of
acceptance. In an admissible schedule each edge of $F$ appears
once, with nonincreasing nonnegative integer ranks. The first
rank $B$ is the largest. For instance, ranks $3,3,1$ on successive
internal edges mean that the first two occur consecutively, then
two exterior edges occur before the third internal one.

Write $\nu_m$ for the law of the accepted edge list of an ordinary
$d$-process on the exterior, with no conditioning on its finish.
For $E=E(F)$, put
\[
 R=2^k L_F,\quad R_0(j,k)=\prod_{l=1}^k(2j+l),\quad
 G(j)=R_0(j,k)P_E(j).
\]
Here $P_E(j)$ is the probability of realizing $F$ starting with
the entire set untouched and $2j$ pairwise nonadjacent exterior
vertices each needing one more edge, all other exterior vertices
being saturated. Write $P_E(j;g)$ for the expectation of $g$ of
the schedule times the indicator of success in this experiment.
The recurrence in \eqref{eq:marked} below will show that
the masses
\[
 \mu_F(\sigma)=\frac{R_0(b,k)}{R}\,P_E(b;\one_{\{\sigma\}}),
 \qquad b=B(\sigma),
\]
give a probability law on admissible schedules. Fix labelings
of the prescribed vertices and their complement throughout.

\begin{theorem}\label{main:history}
Let $d\ge3$ and let $F$ be a fixed labeled $d$-regular graph of
order $k\ge1$. As $m\to\infty$ along $dm$ even, $\mathcal A_F$
has positive probability eventually and
\[
 d_{\rm TV}\bigl(\mathcal L((\Sigma,W)\mid\mathcal A_F),
                       \mu_F\otimes\nu_m\bigr)\longrightarrow0 .
\]
\end{theorem}

In this statement total variation tests the entire exterior list,
whose length grows with $m$. Equivalently the difference of
expectations tends to zero for every sequence of $[0,1]$-valued
tests, which may depend on $m$. Indeed, for each $m$ the indicator
of the points where one mass exceeds the other attains the supremum.

\begin{theorem}\label{main:reconstruct}
Fix $d\ge3$, $s=d+1$ and $n=m+s$. Along $dm$ even, the event
$\D\cap\Rn$ has positive probability eventually. The conditional
law of the full accepted edge list given this event has total
variation distance $o(1)$ from the following experiment.
\begin{enumerate}
\item Choose a uniform $s$-set and use fixed labelings of this set
and its complement.
\item Draw a schedule from $\mu_{K_s}$ on the set and independently
draw a list from $\nu_m$ on its complement.
\item Insert each clique edge with the indicated number of exterior
edges after it. Preserve schedule order at ties and place ranks
exceeding the exterior length before the entire exterior list.
\end{enumerate}
\end{theorem}

Thus the ordinary exterior run can be used even though the
conditioning event forces a regular exterior whenever exactly
one separated clique is present. The limiting first rank has a
tail proportional to $1/j$ (Proposition~\ref{prop:rank}). For a
prescribed isolated regular graph the rank stays bounded in
probability while its conditional expectation tends to infinity
(Corollary~\ref{cor:mean}).

\subsection{A probability law on schedules}
Take $d\ge3$ and a fixed labeled $d$-regular target $F$ of order
$k\ge1$. Use the notation of Section~\ref{sec:terminal}. To retain
the schedule in \eqref{eq:rec}, put $P_\varnothing(j;g)=g(\varnothing)$
for the empty list, and for $U\ne\varnothing$ set
\begin{equation}\label{eq:marked}
 D_U(j)P_U(j;g)=b_jP_U(j-1;g)
             +\sum_{p\in U}P_{U\setminus\{p\}}(j;g_{j,p}),
\end{equation}
where $g_{j,p}(\tau)$ evaluates $g$ on the list obtained by
prepending $(j,p)$ to $\tau$. Omit the first term at $j=0$.
For the constant test $1$ this gives $P_U(j)$. The crossing and
incorrect internal choices contribute zero to the numerator.

\begin{proposition}\label{prop:schedule}
We have $0<R=\lim_j G(j)<\infty$. The masses $\mu_F$ in
Section~\ref{sec:schedules}, extended by zero off the admissible
schedules, are positive on every admissible schedule, sum to one
and satisfy
\[
 \mu_F(B\le j)=G(j)/R\qquad (j\ge0).
\]
\end{proposition}
\begin{proof}
The limit follows from Proposition~\ref{prop:tail}. Induction
on $j+|U|$ in \eqref{eq:marked} gives a positive coefficient
exactly for lists using each edge of $U$ once, in nonincreasing
rank order starting at most at $j$. Indeed, the next entry at
rank $j$ specifies the internal choice, and to get to a lower
rank one takes an exterior step. The empty list occurs precisely
when $U=\varnothing$.

Fix an admissible $\sigma$ of first rank $b$. For $j>b$ only
the exterior term contributes to $P_E(j;\one_{\{\sigma\}})$.
Since $R_0(j,k)b_j=R_0(j-1,k)D_E(j)$, the scaled coefficient
is constant from $b$ onwards. Consequently
\begin{equation}\label{eq:truncate}
 \frac{R_0(j,k)}{R}P_E(j;g)
   =\sum_{\sigma:\, B(\sigma)\le j}\mu_F(\sigma)g(\sigma).
\end{equation}
The sum over admissible schedules here is finite. Take $g=1$
and let $j$ increase to infinity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:history}]
Theorem~\ref{main:components} gives eventual positivity. Sample
the whole exterior process in advance under $\nu_m$, using each
successive exterior edge when its class is chosen. Stop tracking
the coupling at a crossing. Write $M=\lfloor\log\log m\rfloor$,
and fix $\epsilon>0$. Call an exterior list good if at index
$M$ the active vertices are pairwise nonadjacent, have residual
degree one and $|H_M-\beta_M|\le\epsilon$. By
Proposition~\ref{prop:population}, $\nu_m(\mathrm{bad})=o(1)$.

On a good list $w$, keep only histories for which all edges
through arrival at $M$ are exterior. By \eqref{eq:untouched}
this has conditional probability at least
\[
 u_m=\exp(-k\beta_M-k\epsilon-K_{d,k}/M)
\]
for a fixed $K_{d,k}$. Every remaining exterior choice removes
two active vertices, irrespective of the identities of the
partners in $w$. Given $w$, the exterior contribution at each
step is therefore the term with coefficient $b_j$ in
\eqref{eq:marked}, even though the next exterior edge is already
specified. The numerator for an internal choice is one per
required edge, as in that recurrence. Induction on the remaining
steps gives exactly $P_E(M;g(\cdot,w))$ for the subsequent
expectation of the test times success.

For $0\le g\le1$, \eqref{eq:truncate} and
Proposition~\ref{prop:schedule} give
\[
 \frac{P_E(M;g(\cdot,w))}{P_E(M)}
   =\E_{\mu_F}[g(\Sigma,w)\mid B\le M]
   \ge \E_{\mu_F} g(\Sigma,w) - (1-G(M)/R).
\]
Integrating over good exterior lists yields
\[
 \E[\one_{\mathcal A_F}g(\Sigma,W)]
 \ge u_m P_E(M)
 \left(\E_{\mu_F\otimes\nu_m} g
          -(1-G(M)/R)-\nu_m(\mathrm{bad})\right).
\]
The prefactor divided by $\PP(\mathcal A_F)$ tends to
$\ee^{-k\epsilon}$ by the formula for $\beta_M$,
Theorem~\ref{main:components} and Proposition~\ref{prop:tail}.
The losses tend to zero uniformly in the test. Apply the same
lower bound to $1-g$ and then let $\epsilon$ decrease to zero.
\end{proof}

\subsection{The tail of the first rank}
The gain $G(j)-G(j-1)$ in \eqref{eq:gain} is the mass, scaled
by $R$, of schedules starting at $j$. Its numerator $S(j)$
involves a target with one edge already present. To obtain an
equivalent for the gain we need boundedness of this numerator.

\begin{proposition}\label{prop:rank}
There is a finite $S>0$ such that $S(j)\to S$ and
\[
 j\bigl(1-G(j)/R\bigr)\longrightarrow S/(2R).
\]
In particular $\sum_{j<r}(1-G(j)/R)\to\infty$ as $r\to\infty$.
\end{proposition}
\begin{proof}
Use the refined exponent
\[
 r'_U=\min\{k,(k+2-|E\setminus U|)_+\},\qquad
 Q'_U(j)=R_k(j,r'_U)P_U(j).
\]
Then $r'_U\le a(U)$. To see this, put $t=|E\setminus U|$
and $b=k-a(U)$. For $b=1$ at least $d$ edges were deleted from
$E$, and for $b=2$ at least $2d-1$. For $b\ge3$ we have
$2t\ge db$, so again $t\ge b+2$ by integrality. For $b=0$
the assertion is immediate. In particular $r'_\varnothing=0$.

A deletion lowers $r'_U$ by at most one. As in the proof of
Proposition~\ref{prop:tail}, define
\[
 A'_U(j)=\frac{Q'_U(j)}j+
         (2k+2)\sum_{p\in U}A'_{U\setminus\{p\}}(j).
\]
For $j>1$ the ratio of rising factors for parent and child,
divided by $b_j$, is at most $(2j+2k)/b_j\le(2k+2)/j$.
Thus \eqref{eq:rise} and the induction giving \eqref{eq:allow}
give
\[
 A'_U(j-1)-A'_U(j)\ge \frac{Q'_U(j)}{j(j-1)} .
\]
For $U=E\setminus\{p\}$ the exponent equals $k$ both for $U$
and after any further deletion. The rising factors therefore
cancel in the ratio, leaving only $1/b_j$. Hence
\[
 Q'_U(j)-Q'_U(j-1)\le
   \sum_{q\in U}\frac{Q'_{U\setminus\{q\}}(j)}{j(j-1)}.
\]
It follows that $Q'_U+\sum_{q\in U}A'_{U\setminus\{q\}}$ is
nonincreasing on the positive integers. In particular $Q'_U$ is
bounded. Since $R_0(j,k)\le R_k(j,k)$, this bounds $S(j)$.
It is positive and nondecreasing as in the proof of
Proposition~\ref{prop:correction}.

For $j\ge1$ we have
\[
 \frac1{D_E(j)}\le \frac1{2j+k-2}-\frac1{2j+k}.
\]
Sum \eqref{eq:gain} above $J$ and combine with
Proposition~\ref{prop:correction} to obtain
\[
 \frac{S(J)}{2J+k+1}<R-G(J)\le\frac{S}{2J+k}.
\]
This proves the limit and divergence by harmonic comparison.
\end{proof}

By Proposition~\ref{prop:schedule}, the limiting first rank has
infinite mean. More precisely \eqref{eq:gain} gives
$\mu_F(B=j)\sim S/(2Rj^2)$.

\begin{corollary}\label{cor:mean}
Under the hypotheses of Theorem~\ref{main:history},
$\E[B\mid\mathcal A_F]\to\infty$ along $dm$ even.
\end{corollary}
\begin{proof}
For fixed $r$, the conditional mean of $\min(B,r)$ converges by
Theorem~\ref{main:history} and Proposition~\ref{prop:schedule}
to $\sum_{j<r}(1-G(j)/R)$. Apply Proposition~\ref{prop:rank}
and then let $r$ grow.
\end{proof}

\subsection{From a prescribed clique to a random location}
Take $s=d+1$, $m=n-s$. For $n>2s$ let $X$ count the $K_s$
components on a regular finish, setting $X=0$ otherwise. Let
$I=\one_{\D\cap\Rn}$, and let $H$ indicate a regular finish
consisting of $K_s$ and a connected remainder. Then $H\le X$
and $H\le I$. By Theorems~\ref{main:disconnection}
and~\ref{main:components} and Corollary~\ref{cor:saturation},
\begin{equation}\label{eq:masscompare}
 \E X\sim \E I\sim \E H\sim C_d(\log n)^{-sD}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{main:reconstruct}]
Theorem~\ref{main:disconnection} and
Corollary~\ref{cor:saturation} give eventual positivity.
Averaging the conditional laws for a prescribed clique over
uniform locations weights an ordinary history by $X/\E X$.
Indeed, the probability of each prescribed event is the same by
relabeling. The desired weight is $I/\E I$. The difference of
the two weighted expectations of any test in $[0,1]$ is $o(1)$
uniformly, since both measures dominate the one with density
$H/\max(\E I,\E X)$, whose mass tends to one by
\eqref{eq:masscompare}.

On each prescribed event the insertion rule exactly inverts
the extraction of $(\Sigma,W)$. For each internal edge, take the
exterior prefix leaving its specified number of exterior edges
and continue from there. Pull back a test of the full list by
this rule and average the test over the locations. By symmetry
the resulting test on a fixed labeled clique and exterior can
be used in Theorem~\ref{main:history}. The latter, with
$F=K_s$ as in Theorem~\ref{main:components}, replaces the
conditional law by $\mu_{K_s}\otimes\nu_m$ at cost $o(1)$.
This gives the stated experiment.
\end{proof}

Since $d(d+1)$ is even, the condition on $dm$ in
Theorem~\ref{main:reconstruct} is exactly the parity condition
on $dn$ in Theorem~\ref{ext:order}. Thus the reconstruction
proves that theorem. The schedule gives a direct probability
for observing an entire clique at the end.

\subsection{The final edges}

For a terminal history let $B_*$ be the minimum first rank among
$K_s$ components, with $B_*=\infty$ if there is none. The event
$B_*\le j$ says that some such component has all its edges among
the last $j+\binom{s}{2}$ accepted edges. Write $G_s,R_s$
for $G,R$ with target $K_s$.

\begin{corollary}\label{cor:timing}
For each fixed $d\ge3$ and $j\ge0$ an integer, along $dm$ even,
\[
 \PP(B_*\le j\mid\D\cap\Rn)\longrightarrow G_s(j)/R_s .
\]
\end{corollary}
\begin{proof}
Let $Y$ count cliques in $X$ with first rank at most $j$.
By Theorem~\ref{main:history} applied at a fixed location and
Proposition~\ref{prop:schedule}, $\E Y/\E X\to G_s(j)/R_s$.
Here $R_s$ is the positive limit in Proposition~\ref{prop:tail}.
We have
\[
 0\le Y-\one_{\{Y>0\}}\le X-H
\]
since $X=1$ on $H=1$. The comparison \eqref{eq:masscompare},
from Theorems~\ref{main:disconnection} and~\ref{main:components}
and Corollary~\ref{cor:saturation}, makes the expected error
$o(\E I)$. Divide by $\E I$.
\end{proof}

At $j=0$ the event in Corollary~\ref{cor:timing} is exactly the
reservation of some $s$-set until its exterior is full. Since
$G_s(0)=s!$ and $C_d=(D!)^s R_s/s!$, the elementary construction
accounts for a limiting fraction $(D!)^s/C_d$ of all disconnected
regular finishes.

\section{The cubic constant and the last nine edges}\label{sec:cubic}

For Theorem~\ref{ext:median} we need to place the probabilities
for the last eight and nine steps on opposite sides of one
half. A backward recursion controls the error in the
normalizing constant $C_3$ and in the required probabilities.

The order of the accepted edges carries further information. Given
a disconnected cubic finish, the limiting probability that the
\emph{last six edges} form a $K_4$ is $16/C_3$, about $0.2153$.
The chance that some $K_4$ component is made entirely in the final
nine steps tends to about $0.5375$, up from about $0.4636$ for
eight steps. Theorems~\ref{main:history} and~\ref{main:reconstruct}
describe the whole edge order. Corollaries~\ref{cor:timing}
and~\ref{cor:median} give these probabilities. Corollary~\ref{cor:span}
locates the median and shows that the mean diverges.

\subsection{An adjoint bound}
Direct truncation controls the error by summing future gains.
For higher precision we instead propagate weights backwards.
At large indices rational functions give upper and lower bounds
that can be checked by coefficient signs.

For $E=E(K_4)$ the deletion recursion has a useful transpose.
Write
\[
 (Hw)_U=\sum_{p\in E\setminus U}w_{U\cup\{p\}},\qquad
 V_j(w)=R_0(j,4)\sum_{U\subseteq E}w_U P_U(j).
\]
Weights depending only on $(e,a)=(|U|,a(U))$ retain this property
under $H$. Among the $6-e$ possible insertions, $\binom a2-e$
preserve $a$, $\binom{4-a}2$ increase it by two, and the rest
increase it by one.

\begin{proposition}\label{prop:cubic-constant}
For the cubic target $K_4$, let $L=\lim_{j\to\infty}j^4P_E(j)$.
Then $(\log n)^8\PP(\D\mid\Rn)\to C_3=32L/3$ along even $n$ and
\[
 74.310320052973<C_3<74.310320052978 .
\]
\end{proposition}
\begin{proof}
For a lower bound choose weights $w(j)$ such that, for $j\ge1$,
\begin{equation}\label{eq:adjoint}
 D_U(j)w_U(j-1)-(Hw(j-1))_U\le D_E(j)w_U(j).
\end{equation}
Then $V_{j-1}(w(j-1))\le V_j(w(j))$. Indeed, multiply by
$P_U(j)$ and sum over $U$, using \eqref{eq:rec} and
$R_0(j,4)b_j=R_0(j-1,4)D_E(j)$. Reverse the inequalities
for an upper bound.

For $t=256+x$, $x\ge0$, set $Q(x)=\prod_{i=1}^{10}(t+i)$
and $w_U(t)=Q(0)T_U(x)/Q(x)$. Take
$T_E(x)=14224896000\,Q(x)$, so $w_E(t)$ is constant, say $M$.
Choose $T_U$ in decreasing order of $e$, with degree at most
$4+e$. For a lower bound require nonpositive coefficients in
\[
 F_U(x)=(x+267)\bigl[D_U(t+1)T_U(x)-(HT(x))_U\bigr]
             -(x+257)D_E(t+1)T_U(x+1).
\]
This implies \eqref{eq:adjoint} at $j=t+1$. For an upper bound
require nonnegative coefficients.

Here are the integer calculations specifying the polynomials.
For $U\ne E$ start at $T_U=0$. For $u=4+e,\ldots,1$ add
\[
 -\frac{[x^{u+2}]F_U}{2(6+a-u)}x^u
\]
to $T_U$, recomputing $F_U$ at each step. Indeed, adding $x^u$
changes $F_U$ by a polynomial of degree $u+2$ with leading
coefficient $2(6+a-u)>0$. These divisions are exact. The remaining
$F_U$ has degree at most two. Write
$B=(x+267)D_U(t+1)-(x+257)D_E(t+1)$, whose coefficients through
degree two are positive. For the constant term of $T_U$ take
the floor of the minimum, over $0\le i\le2$, of
$-[x^i]F_U/[x^i]B$. For the upper bound take the ceiling of
the maximum.

For $j=256,\ldots,1$ keep $w_E=M$. For the other sets in
decreasing order of $e$, put
\[
 w_U(j-1)=\left\lfloor
 \frac{D_E(j)w_U(j)+(Hw(j-1))_U}{D_U(j)}
 \right\rfloor ,
\]
adding one for the upper bound. For $S=\sum_U w_U(0)$ this gives
\begin{align*}
 M&=21257100500638666378737460838400000,\\
 S_-&=98726371350042031755682386207869427,\\
 S_+&=98726371350047786344736346490576733 .
\end{align*}

For $e\le5$ the contribution to $V_j$ is $O(j^{e-2}P_U(j))=o(1)$,
since $e-1\le r_e$ and $Q_U(j)/j\to0$ by the increment estimate preceding
\eqref{eq:allow}. Hence $V_j(w(j))\to16 M L_{K_4}$,
whereas $V_0(w(0))=24S$ since every $P_U(0)=1$.
By Theorem~\ref{main:disconnection}, $C_3=32L_{K_4}/3$
is the limit of the scaled conditional probability. Thus
$16S_-/M\le C_3\le16S_+/M$, giving the stated interval.
\end{proof}

The script \texttt{checks/adjoint.py} constructs the polynomials.
In Lean, \texttt{cubicConstant} verifies the coefficient signs,
the rounded recursion and the comparison with the limit.

Proposition~\ref{prop:cubic-constant} proves the first assertion
of Theorem~\ref{ext:median}.

\subsection{Location of the median}
Put $F_4(j)=G_4(j)/R_4$, the limiting distribution function
in Corollary~\ref{cor:timing} for $d=3$.

\begin{corollary}\label{cor:median}
For $C_3=\lim_{n\to\infty,\ n\ \mathrm{even}}(\log n)^8\PP(\D\mid\Rn)$
in the cubic process, $F_4(0)=16/C_3$ and
\[
\begin{array}{rcrcl}
 0.21531 &<& F_4(0) &<& 0.21532,\\
 0.46362 &<& F_4(2) &<& 0.46363,\\
 0.53754 &<& F_4(3) &<& 0.53755 .
\end{array}
\]
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:tail} and
Proposition~\ref{prop:cubic-constant},
$R_4=16L_{K_4}=3C_3/2$. Since $G_4(0)=24$, the equality
follows. For the bounds, start the backward recursion at index
$j$ with weight $10^{12}$ at $E$ and zero elsewhere. Its value
is $10^{12}G_4(j)$. The sums of the weights at zero using the
lower and upper rounding rules are
\[
\begin{array}{c|rr}
 j&T_-&T_+\\ \hline
 0&1000000000000&1000000000000\\
 2&2153259207912&2153259208226\\
 3&2496577408821&2496577409472 .
\end{array}
\]
Use $24T_-\le 10^{12}G_4(j)\le24T_+$ and the enclosure of $C_3$.
\end{proof}

Let $T_n$ be the length of the shortest final segment containing
all the edges of some $K_s$ component, recording \emph{zero} if
there is no such component. Equivalently, $T_n=q+B_*$ when
$B_*<\infty$, with $q=\binom{s}{2}$. This convention ensures that
runs without a clique contribute nothing to the mean.

\begin{corollary}\label{cor:span}
For each fixed $d\ge3$, along $dn$ even,
\[
 \E[T_n\mid\D\cap\Rn]\longrightarrow\infty .
\]
For $d=3$ and all sufficiently large even $n$,
\[
 \PP(T_n>8\mid\D\cap\Rn)>\tfrac12>
 \PP(T_n>9\mid\D\cap\Rn).
\]
Thus the unique median is nine.
\end{corollary}
\begin{proof}
By Theorem~\ref{main:disconnection} the conditional probability
that no clique occurs tends to zero. For each fixed $j$,
Corollary~\ref{cor:timing} therefore gives
\[
 \PP(T_n>q+j\mid\D\cap\Rn)\longrightarrow 1-G_s(j)/R_s .
\]
Summing over $0\le j<r$ gives a lower bound on the conditional
mean whose limit tends to infinity with $r$ by
Proposition~\ref{prop:rank}. For $q=6$ apply
Corollary~\ref{cor:median} at $j=2,3$.
\end{proof}

This proves Theorem~\ref{ext:median}.

\section{Discussion}\label{sec:discussion}

\subsection{Mathematical implications and limitations}

The meeting example explains the power of the logarithm. For
a prescribed regular group, each member costs a factor of
order $1/(n(\log n)^{d-1})$. The choices of labels cancel
the powers of $n$. The remaining penalty favors the smallest
group compatible with the conditioning. In the cubic process
at even orders this means four people if every place must be
filled, and two if places can stay empty.

Why did the simulations suggest an inverse square? On the
plot of $-\log p_n$ against $\log n$ in~\cite{connected},
the leading term predicts slope $8/\log n$, equal to two
at $n=\ee^4\approx54.6$. This is a comparison of slopes of
the proposed curves only. At $n=50$ the asymptotic formula
gives about $0.00135$, while the reported estimate is
$0.000086122$~\cite[Table~1, p.~69]{connected}.

\subsection{Open questions and promising directions}

How fast does the mean in Corollary~\ref{cor:span} grow?
Proposition~\ref{prop:rank} gives a tail proportional to $1/j$
for the limiting rank of the first clique edge. The history law controls bounded tests.
Summing the tails requires an estimate uniform in $j$ and $n$
and a bound for the contribution of very early edges.

For which growing sizes $k=k(n)$ does~\eqref{eq:prescribed}
give small relative error uniformly over regular graphs $F$?
This would determine how far a description by isolated
groups can extend beyond the smallest split. The cut
estimate~\eqref{eq:small} is uniform. The remaining problem
is to control the dependence on $k$ in the passage
to~\eqref{eq:transfer}.

\subsection{AI usage}

Generative AI (OpenAI Codex, GPT-6) assisted with the literature
search, probability estimates, recurrence, numerical certificates,
writing, Lean proofs and tests. Separate AI reviews examined the
proofs, the source attributions and the correspondence between
the mathematical and formal statements. No human verification
is claimed.

\subsection{Lean formalization}

The Lean~4 library \texttt{LateClique}~\cite{leanLateClique}
proves the numbered results in the proof sections from the finite process, sampling
ordered pairs and recording unordered edges. The declaration
\texttt{wormald} gives the elementary disproof and
\texttt{disconnectionLaw} gives Theorem~\ref{main:disconnection}.
The declarations \texttt{historyLaw} and
\texttt{disconnectedHistoryLaw} describe the entire edge order.

The proofs in Section~\ref{sec:cubic} correspond to
\texttt{cubicConstant}, \texttt{cubicMedian} and \texttt{finalSpanLaw}.
The component ratios and higher-degree decimals from
\texttt{checks/bounds.py} are separate calculations.

The Lean proofs use the discrete process. The continuous-time
limit in~\cite{he}, the alternative argument in Section~\ref{sec:counts}
and the interpretation of the simulations lie outside Lean.

\end{document}